\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={LEF Growth and Residual Girth of Wreath Products over the Heisenberg Group}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
\title[Wreath products over the Heisenberg group]{LEF Growth and Residual Girth of Wreath Products over the Heisenberg Group}
\author{Luca Blanchi}
\date{December 16, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
Let $A$ be a nontrivial finite abelian group and $G$ an infinite finitely generated virtually nilpotent group. We prove that the LEF growth and the residual girth of $A\wr G$ are exponential if $G$ is virtually abelian and superexponential otherwise. The key case is the integral Heisenberg group $H$. For $n\ge2$, every finite group admitting a local embedding of the radius-$n$ ball of $A\wr H$ has order at least $\exp(cn^{3/2})$, and some finite quotient of order at most $\exp(Cn^{5/2}(\log n)^3)$ separates this ball. The lower bound uses the Jordan blocks of the central generator acting on translates of a lamp. For the upper bound we evaluate sparse polynomials in the central generator at roots of unity.
\end{abstract}
\maketitle

\section{Introduction}

How small can a finite group be if it reproduces the multiplication table of a word ball? For a finitely generated group $W$ with a fixed finite symmetric generating set, let $L_W(n)$ be the least order of a finite group admitting an injection $\phi$ of $B_W(n)$ such that
\[
 \phi(uv)=\phi(u)\phi(v)\qquad (u,v,uv\in B_W(n)).
\]
This is the LEF growth of $W$. Requiring $\phi$ to extend to a homomorphism on $W$ gives the residual girth $R_W(n)$. An empty minimum is infinite. Changing generators rescales the radius by at most a constant factor.

Write $A\wr G=(\bigoplus_G A)\rtimes G$ for the restricted wreath product, with $G$ acting by left translation. For a nontrivial finite centreless lamp group $A$ and a finitely generated LEF base $G$, Bradford \cite[Theorem 1.9]{Bradford} obtained a lower bound for $\log L_{A\wr G}$ proportional to the size of a ball in $G$ of comparable radius. For a comparison with symmetric and elementary enrichments, see Bradford \cite[Theorem 1.4 and the ensuing discussion]{BradfordExt}. The argument counts commuting subgroups generated by the switches at distinct sites. When $A$ is abelian, commutation alone gives no control over their intersections. Bradford \cite[Problem 7.1(c)]{Bradford} asked for computations of LEF growth when the lamp group has nontrivial centre.

Throughout, $A$ is a nontrivial finite abelian group. Let
\[
 H=\langle x,y,z\mid xy=zyx,\ xz=zx,\ yz=zy\rangle
\]
be the integral Heisenberg group.

\begin{theorem}\label{main}
For $W=A\wr H$ there are constants $c,C>0$ such that for $n\ge2$,
\[
 \exp(cn^{3/2})\le L_W(n)\le R_W(n)
 \le \exp\big(Cn^{5/2}(\log n)^3\big).
\]
\end{theorem}

The centre of $H$ enters both bounds. A walk of length $O(n)$ can switch lamps independently at $n$ consecutive central sites, yet it can reach any one of the first $n^2$ sites. For a switch of prime order, these walks yield a cyclic module of dimension $\gg n$ unless the target already satisfies the lower bound. We exploit the relation $xy=zyx$ on subquotients of the spaces generated by its horizontal translates. In the opposite direction, a short walk visits few sites, so each polynomial in the central variable has few terms even when its degree is quadratic in $n$.

For comparison, the coset construction suggested by the systolic growth of $H$ \cite[p.~529]{BC} gives $R_W(n)\le\exp(O(n^4))$. Take $m=10n$ and $H_m=\langle x^m,y^m,z^{m^2}\rangle$. The map $g\mapsto gH_m$ separates the $2n$-ball by the normal form bounds in Section~3. Summing lamps on each left coset is $H$-equivariant, so the resulting action on $m^4$ sites gives a quotient separating the $n$-ball. The permutation image has order at most $m^6$, since reduction of all three coordinates modulo $m^2$ has kernel contained in $H_m$.

\begin{corollary}\label{classification}
Let $G$ be infinite, finitely generated and virtually nilpotent. If $G$ is virtually abelian, then
\[
 \log L_{A\wr G}(n)\asymp\log R_{A\wr G}(n)\asymp n.
\]
Otherwise $\log R_{A\wr G}(n)\ge\log L_{A\wr G}(n)\gg n^{3/2}$.
\end{corollary}

Here and below the implicit constants are independent of $n$.
The bounds in Theorem~\ref{main} leave the following question open.

\noindent\textbf{Question.} What are the orders of $\log L_{A\wr H}(n)$ and $\log R_{A\wr H}(n)$? In particular, are both comparable to $n^{3/2}$ when $A$ is cyclic of prime order?

\section{The central action in a local embedding}

For the lower bound we may restrict to a lamp of prime order $p$, since inclusion of a finitely generated subgroup increases word lengths by at most a constant factor. Use the generators $x,y,z$ and the switch $e$ at the identity, together with their inverses. Fix a local embedding into a finite group $Q$ and put
\[
 N=\lfloor n/(100p)\rfloor,\qquad D=\log_p |Q|.
\]
We work with $n$ sufficiently large. Write $X,Y,Z$ for conjugation ($a\mapsto gag^{-1}$) by the images of $x,y,z$, and still write $e$ for the image of the switch. The defining relators of $H$ have bounded length, so the images of the base generators define a homomorphism from $H$ to $Q$. In particular
\[
 XY=ZYX,\qquad XZ=ZX,\qquad YZ=ZY.
\]

\subsection{A filtration of lamp subgroups}
For $0\le j\le N^2$, write $j=Nq+r$ with $0\le r<N$. Then
\[
 z^j=x^Ny^qx^{-N}y^{-q}z^r
\]
has length at most $5N$. Thus for words $w$ of length at most $N$ in $x^{\pm1},y^{\pm1}$, the elements
\[
 w(X,Y) Z^j e,\qquad 0\le j\le N^2,
\]
are images of switches of length at most $12N+1$. The short representative of $z^j$ suffices here because the base relations hold in $Q$. Pairwise products in either order and all powers up to $p$ lie within the original radius. Consequently these elements generate an elementary abelian group of dimension at most $D$ over $\mathbb F_p$.

The vectors $e,Ze,\ldots,Z^{N-1}e$ are independent. Indeed, for $0\le a_j<p$ the word
\[
 e^{a_0}z e^{a_1}z\cdots z e^{a_{N-1}}z^{-(N-1)}
\]
has length at most $(p+1)N$. Its image is the sum of the $a_j Z^j e$ in additive notation, and injectivity distinguishes every choice of coefficients.

We may assume $D<N^2$. At the first dependence in $e,Ze,\ldots,Z^{N^2}e$, the span of the preceding vectors is stable under $Z$. It contains every subsequent vector, so by invertibility
\[
 U=\langle Z^j e:0\le j\le N^2\rangle,\qquad ZU=U.
\]
Set $V_i=\sum_{|w|\le i}w(X,Y)U$ for $0\le i\le N$. These nested spaces are $Z$-invariant. Both $X$ and $Y$ embed $V_i$ into $V_{i+1}$ for $i<N$.

\subsection{A determinant on a common quotient}
We cannot take determinants on $V_i$ directly, since $X$ and $Y$ need not preserve it. We look for a quotient of two kernels on which three consecutive stages agree. This gives both products $XY$ and $YX$ on the same module.

Extend scalars to $K=\overline{\mathbb F}_p$. Fix an eigenvalue $\lambda$ of $Z$ on $U$, of multiplicative order $q$, and write $T=Z-\lambda I$. Let $E_i$ be the generalized $\lambda$-eigenspace in $V_i$. Since $U$ is cyclic, $E_0$ consists of one Jordan block, say of length $L$. The largest block in every $E_i$ has length $L$, because all the translates commute with $Z$.

\begin{lemma}\label{blocks}
Uniformly in $\lambda$, either $\dim E_N\gg NL$ or $\dim E_N\gg q L^{5/3}$.
\end{lemma}

\begin{proof}
Write $F_i(j)=\ker(T^j|_{E_i})$ and
\[
 r_i(j)=\dim\big(F_i(j)/F_i(j-1)\big).
\]
This counts blocks of length at least $j$. It decreases weakly with $j$ and increases weakly with $i$, since inclusion induces injections on these quotients. Put $J=\{\lceil L/2\rceil,\ldots,L\}$ and $R=r_N(\lceil L/2\rceil)$. We have $\dim E_N\ge LR/2$, which suffices if $R\ge N/16$.

Otherwise telescoping gives
\[
 \sum_{i=0}^{N-2}\sum_{j\in J}\big(r_{i+2}(j)-r_i(j)\big)\le 2R|J|.
\]
For some $i$, at least half the heights in $J$ have equal ranks at stages $i$ and $i+2$. For each common rank $r$ these heights form an interval $[u,v]$ by monotonicity. The rank is also $r$ at stage $i+1$ throughout the interval.

Put $g=v-u+1$. The inclusions identify the three quotients
\[
 F_s(v)/F_s(u-1),\qquad s=i,i+1,i+2,
\]
since their dimensions are all $rg$. Each is free of rank $r$ over $K[t]/(t^g)$, with $t$ acting by $T$. Indeed no block ends at a height from $u$ to $v-1$, and each block reaching $v$ contributes one chain of length $g$.

For $X$ and $Y$, injectivity and commutation with $T$ imply that a vector maps into $\ker T^{u-1}$ only if it already belongs to that kernel. Hence the induced maps between successive quotients are injective. They are therefore automorphisms of the common module. The two maps induced by $X$ agree under the identifications, as both come from the same conjugation, and likewise for $Y$. We may now take determinants in $XY=ZYX$ to obtain
\[
 (\lambda+t)^r=1\pmod{t^g}.
\]
Thus $q\mid r$ and $g\le p^{v_p(r)}$. Indeed if $r=p^a b$ with $p\nmid b$, the first nonconstant term of $(\lambda^{p^a}+t^{p^a})^b$ has degree $p^a$.

At least one interval occurs, and each rank contributes at most one. Since $p\nmid q$, setting $M=\lfloor R/q\rfloor$ gives
\[
 L/4\le \sum_{s=1}^M p^{v_p(s)}
 \le \sum_{a=0}^{\lfloor\log_p M\rfloor} p^a\lfloor M/p^a\rfloor
 \ll M^{3/2}.
\]
Hence $R\gg qL^{2/3}$, proving the second bound.
\end{proof}

\subsection{Summing over the eigenvalues}
Restore the subscripts $L_\lambda,q_\lambda$. We have $\sum L_\lambda=\dim U\ge N$. If eigenvalues satisfying the first bound of Lemma~\ref{blocks} account for at least $N/3$ of this sum, then $D\gg N^2$. If those satisfying the second with $q_\lambda>\sqrt N$ account for at least $N/3$, then $D\gg N^{3/2}$. Otherwise the remaining eigenvalues contribute at least $N/3$. There are at most $q$ roots of order $q$, so H\"older's inequality on this last set gives
\[
 \frac N3\le\sum L_\lambda
 \le\Big(\sum q_\lambda L_\lambda^{5/3}\Big)^{3/5}
    \Big(\sum q_\lambda^{-3/2}\Big)^{2/5}
 \ll D^{3/5} N^{1/10}.
\]
This again gives $D\gg N^{3/2}$.

\section{Separating the ball in a finite quotient}

Use $x,y,z$, their inverses and all nonzero switches at the identity. In a word of length at most $2n$, each visited site $x^iy^jz^h$ has $|i|,|j|\le 2n$ and $|h|\le 6n^2$, since interchanging two horizontal letters changes $h$ by at most one. At most $2n$ lamps are lit.

Arnold, Giesbrecht and Roche \cite[Lemma 8]{AGR} bound collisions modulo $z^t-1$ for a fixed sparse polynomial and a random prime $t$. We need only one isolated term, but the primes must work simultaneously for all supports. Each $t$ costs $O(t^2)$ in the logarithm of the quotient order, so we seek a short list.

\begin{lemma}\label{primes}
Fix a prime $p$. For all sufficiently large $n$ there exist $M=\lceil K\sqrt n\log n\rceil$ distinct primes $t\asymp n\log n$, for a constant $K>0$, with the following properties.
\begin{enumerate}
\item The multiplicative order of $p$ modulo each $t$ is at least $\sqrt n$.
\item For every nonempty $S\subset[-6n^2,6n^2]\cap\mathbb Z$ of size at most $2n$, more than half the primes have a residue class containing exactly one member of $S$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a large integer $B$. The prime number theorem supplies a pool of $Bn$ primes in $[B'n\log n,2B'n\log n]$ satisfying the first condition if $B'$ is sufficiently large. Indeed the excluded primes in this interval divide $\prod_{1\le j\le\sqrt n}(p^j-1)$, whose logarithm is $O_p(n)$, so there are $O_p(n/\log n)$ of them. A nonzero difference of two integers in the given interval of central exponents is divisible by at most one pool prime.

Call a prime bad for $S$ if it has no singleton class. Suppose at least half of some selection of $M$ primes are bad for $S$, and put $s=|S|$. We show that a subset of at most $12\sqrt s$ points already contains a colliding pair for at least $M/4$ selected primes.

For each bad prime, pairing within residue classes gives at least $s/3$ disjoint pairs. Retain each point independently with probability $\min(1,3/\sqrt s)$. For any one bad prime the probability of retaining no complete pair is at most $e^{-3}$. The expected sample size is at most $3\sqrt s$. By Markov's inequality the probability of exceeding $12\sqrt s$ points or missing at least half the bad primes is at most $1/4+2e^{-3}<1$. This proves the assertion.

Now choose the $M$ primes uniformly without replacement. For a fixed sample of at most $12\sqrt{2n}$ points, at most $144n$ pool primes divide a difference of two sample points. The probability of choosing at least $M/4$ of these is at most
\[
 2^M(144/B)^{M/4},
\]
by summing over sets of positions in the draw. This decays exponentially in $M$ for large $B$. There are at most $\exp(O(\sqrt n\log n))$ possible samples. Taking $K$ large proves the lemma.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{main}]
First let $A=\mathbb Z/p^a\mathbb Z$ and write $W=A[H]\rtimes H$, with the additive group of the group ring as the lamp subgroup. It suffices to keep every nonidentity element of $B_W(2n)$ out of the kernel.

For each $(f,g)$ in this ball with $f\ne0$, write $f=p^v f_0$ where $v<a$ is the least valuation of a nonzero coefficient. List the reductions of these $f_0$ modulo $p$, together with $g-1$ over $\mathbb F_p$ for the nonidentity base elements $g$ occurring in the ball. There are at most $\exp(O(n))$ tests, by counting words. Each test has the form
\[
 P=\sum_{i,j} x^i y^j f_{ij}(z)\in\mathbb F_p[H],
\]
where the $f_{ij}$ are Laurent polynomials with the support bounds above.

\emph{Central characters.}
Choose the primes of Lemma~\ref{primes} once for all tests. Fix a test and a nonzero $f_{ij}$. For more than half the primes $t$, its reduction modulo $z^t-1$ has a nonzero coefficient coming from a singleton class. The representative of degree less than $t$ also has a missing coefficient since $t>2n$. It cannot vanish at all primitive $t$th roots, for then it would be a scalar multiple of $1+z+\cdots+z^{t-1}$.

\emph{The horizontal coordinates.}
For each $t$ take one representative $\omega$ of every Frobenius orbit of primitive $t$th roots. Each orbit has length $d=\operatorname{ord}_t(p)$. On a basis $(e_s)_{s\in\mathbb Z/t\mathbb Z}$ over $\mathbb F_{p^d}$ use the shift and diagonal matrices
\[
 X e_s=e_{s+1},\qquad Y e_s=u\omega^{-s}e_s,\qquad Z=\omega I,
\]
where $u$ is uniform in $\mathbb F_{p^d}^{\times}$, independently for each orbit and prime. These matrices satisfy $XY=ZYX$ and give a representation $\rho$ of $H$. For the classical complex version of this construction see \cite[Theorem 2]{GH}.

At an orbit detecting $f_{ij}$, the $e_i$-coordinate of $\rho(P)e_0$ is
\[
 \sum_{j'} u^{j'} f_{ij'}(\omega).
\]
Indeed $t>4n$ keeps distinct horizontal exponents $i$ distinct modulo $t$. This Laurent polynomial is nonzero and becomes a polynomial of degree at most $4n$ after multiplication by $u^{2n}$. Its probability of vanishing is at most $4n/(p^d-1)\le p^{-d/2}$ for large $n$. There is a detecting orbit for each of more than $M/2$ primes, since Frobenius preserves vanishing. Thus the probability that a given test fails in all components is at most
\[
 p^{-M\sqrt n/4}.
\]
Summing over the list gives a bound less than one for large $n$. Fix a choice for which every test survives.

\emph{Lifting the representations.}
For each orbit take a monic lift over $A$ of the degree-$d$ irreducible polynomial defining its field. The quotient of $A[T]$ by this lift is a ring $S$ free of rank $d$ over $A$, with residue field $S/pS=\mathbb F_{p^d}$. Lift $u$ to any unit and $\omega$ to a root of $T^t-1$ in $S$. The latter lift exists successively modulo each power of $p$ because $t\omega^{t-1}$ is a unit modulo $p$. The same matrices still satisfy the relations, including at the cyclic shift from $t-1$ to zero.

Let $V$ be the direct sum of the lifted modules, $v_0$ the vector with component $e_0$ in each, and $\pi$ the resulting representation, extended linearly to $A[H]$. The map
\[
 (f,g)\longmapsto (\pi(f)v_0,\pi(g))\in V\rtimes\pi(H)
\]
is a homomorphism by the left translation action. For each tested configuration $f=p^v f_0\ne0$, some coordinate of $\pi(f_0)v_0$ is a unit, so multiplication by $p^v$ leaves it nonzero. The tests $g-1$ ensure $\pi(g)\ne I$ for every required $g\ne1$.

Each orbit contributes $atd\log p$ to $\log|V|$. In that component every base element acts by a scalar times a shift and a power of the diagonal matrix with entries $\omega^{-s}$. There are at most $|S|t^2$ such matrices. With $(t-1)/d$ orbits per prime, the logarithm of the order of the image is at most
\[
 O_{p,a}\Big(\sum_t t^2\Big)=O_{p,a}\big(n^{5/2}(\log n)^3\big).
\]
Finally project a general finite abelian lamp onto its cyclic prime-power summands, retaining the base in each projection. The product of the finitely many quotients separates the ball with the same bound up to a constant in the exponent.
\end{proof}

\section{Virtually nilpotent bases}

\begin{proof}[Proof of Corollary~\ref{classification}]
An infinite base contains geodesic segments of arbitrary length. Switching a fixed nonzero lamp independently at each vertex of such a segment gives exponentially many elements in a ball of comparable radius.

Suppose first that $G$ is virtually abelian. Choose a subgroup $\Lambda\cong\mathbb Z^d$ of index $h$. Its inverse image in $A\wr G$ is isomorphic to $A^h\wr\Lambda$, by decomposing the sites into the $h$ orbits of $\Lambda$.

The linearity of standard wreath products was classified by Vapne and Wehrfritz (see \cite{Wehrfritz}). We recall a direct construction for each cyclic summand $C_{p^a}$ of $A^h$. It gives a faithful representation of $C_{p^a}\wr\Lambda$ over $K=\mathbb F_p(X_1,\ldots,X_d)$. On $K[u]/(u^{p^a})$ let $v\in\Lambda$ act by $u\mapsto X^v u$, with $X^v$ the corresponding Laurent monomial. The switch at $v$ acts by multiplication by $1+X^v u$. These operators satisfy the wreath product relations. For a nonzero configuration with exponents $0\le e_v<p^a$, put $j=\min_{e_v\ne0} v_p(e_v)$. The coefficient of $u^{p^j}$ in the product of the multipliers is
\[
 \sum_{v:e_v\ne0}(e_v/p^j)X^{p^j v}\ne0
 \quad\text{in }K.
\]
Thus the lamp action is faithful. Applying an operator to $1$ detects its lamp part, and the substitutions act faithfully on $u$.

By Bou-Rabee and Cornulier \cite[Theorem 1.1]{BC}, each cyclic summand therefore gives residual girth at most exponential. Taking products gives the same bound for the inverse image of $\Lambda$. To pass to $A\wr G$, intersect the radius-$2n$ ball with this subgroup. Schreier rewriting puts the intersection in a subgroup ball of radius $O(n)$. A separating kernel there has at most $h$ conjugates in the whole group. Their intersection is normal, still has at most exponential index and meets the radius-$2n$ ball only at the identity.

Finally suppose $G$ is not virtually abelian. Take a torsion-free nilpotent subgroup $P$ of finite index, as every finitely generated nilpotent group is virtually torsion-free. Its nilpotency class $s$ is at least two. Choose $x\in P$ and $y\in\gamma_{s-1}(P)$ in the lower central series with $z=[x,y]\ne1$. Then $z$ is central in $P$ and has infinite order. Commuting a relation $x^iy^jz^k=1$ with $x$ and $y$ forces $j=i=0$, and then $k=0$. Hence $G$ contains $H$. Restriction to $A\wr H$ and Theorem~\ref{main} give the lower bound.
\end{proof}

\end{document}